\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{booktabs,capt-of,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={ARRIVAL Is in P}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\soft}{\widetilde O}
\newcommand{\W}{\mathcal W}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\title{ARRIVAL is in P}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{November 24, 2026}

\begin{document}
\maketitle
\begin{abstract}
In ARRIVAL, a token moves through a directed graph. Successive
departures from the same vertex alternate between its two outgoing
arcs, beginning with the arc labeled $0$. The question is whether the token
ever reaches a specified destination. The walk can take exponentially
many steps. We prove that ARRIVAL is in P.

\end{abstract}

\noindent {\bf Use of AI}: The author discovered various parts of the proofs using Codex.

\section{Introduction}\label{sec:intro}

An ARRIVAL instance~\cite{arrival} consists of a finite set $V$ of
$N$ vertices, two successor maps $s_0,s_1\colon V\to V$, and vertices
$o,d\in V$ called the origin and destination. The arc labeled $b$
out of $v$ leads to $s_b(v)$, for $b\in\{0,1\}$. Self-loops and
coincident successors are allowed.

A token starts at $o$. When it is at $v\ne d$ and has previously
departed from $v$ exactly $c_v$ times, it moves to $s_{c_v\bmod 2}(v)$.
Thus the departures at each vertex use the labels $0,1,0,1,\dots$
independently of the counts at the other vertices. The token stops
on its first visit to $d$, which occurs at time zero if $o=d$.
ARRIVAL asks whether such a visit occurs. Even a walk that reaches
$d$ can take exponentially many steps in $N$~\cite[Figure~1]{arrival}.

\paragraph{Main result.}
In a \emph{terminating instance}, there are two distinguished
terminals $\top$ and $\bot$, and the other vertices are called
switches. The token starts at a switch and stops at either terminal.
Every switch has a directed path to at least one terminal. This
condition guarantees that the alternating walk stops
(Lemma~\ref{lem:bounded}).

To reduce ARRIVAL to this setting, first find the vertices that
can reach $d$ in the directed graph. If $o=d$, answer yes. If $o$
cannot reach $d$, answer no. Otherwise keep the vertices that can
reach $d$, use $\top$ in place of $d$, and redirect any arc that
leaves this set to $\bot$. The original walk reaches $d$ exactly
when the reduced walk reaches $\top$ (Lemma~\ref{lem:reduction}).

\begin{theorem}\label{th:main}
There is a deterministic algorithm that, given a terminating instance
with $n\ge1$ switches, returns its terminal and the exact departure
count of every switch in $O(n^5\log^2(n+2))$ indexed bit operations,
including the time to write the binary output. Consequently, for an
ARRIVAL instance given by fixed-width successor lists of total length
$L$ bits, the decision problem takes $O(L^5)$ indexed bit operations,
including the reduction. In particular, $\mathrm{ARRIVAL}\in\mathrm{P}$.
\end{theorem}

A switch with $y_v$ departures uses its arcs labeled $0$ and $1$
exactly $\lceil y_v/2\rceil$ and $\lfloor y_v/2\rfloor$ times,
respectively. The output therefore gives the full vector of labeled
arc counts. Corollary~\ref{cor:distance} refines the running time
using the maximum, over switches, of the shortest directed
distance to $\{\top,\bot\}$.

\paragraph{Proof outline.}
Write $y^*_v$ for the true departure count at switch $v$. The
deterministic state consists of the token's position and one parity
bit per switch. A terminating run cannot repeat a state, so
$K=n2^n+1$ exceeds every $y^*_v$ (Lemma~\ref{lem:bounded}).

In a trial, select a \emph{menu} of prefix lengths at each switch,
including $0$ and $K$. Consecutive menu points delimit blocks of the
first $K$ letters of the alternating word $0101\cdots$. Sort each
block by moving its zeros before its ones. The resulting word has at
most two runs of equal letters per block. Append a letter that sends
the token to an overflow terminal if it uses all $K$ ordinary
letters and tries to leave that switch again. This guarantees that
each trial returns a terminal and a departure vector.

To test a trial with counts $y_v$, compare the numbers of zeros in the
trial and alternating prefixes of lengths $y_v$ and $y_v-1$ whenever
those lengths lie in $[0,K]$. If the trial reaches $\top$ or $\bot$,
agreement at $y_v$ gives the same count of each label. When $y_v>0$,
agreement at $y_v-1$ also identifies the last label, by taking the
difference of the two consecutive zero counts. The alternating
prefixes of lengths $y_v$ then satisfy the same balance equations
and induce the same acyclic graph of last exits as the completed
trial. The last-exit criterion therefore certifies the
trial's terminal and counts for the alternating walk
(Lemma~\ref{lem:last} and Corollary~\ref{cor:transfer}). The acceptance
test requires agreement and a terminal in $\{\top,\bot\}$.

Sorting preserves prefix counts at menu points. Thus each
discrepancy marks the open gap between two consecutive menu points,
with at most two marked gaps per switch. A trial that reaches
the overflow terminal is also rejected. To see why a rejection
provides useful information, imagine adding the true counts and
their nonnegative predecessors to the menus. The refined words
then give the true outcome. If the refinement avoids all marked
gaps, it also preserves the original trial's inspected prefix
counts and hence its outcome. The two outcomes would coincide,
which would make the original trial pass the acceptance test.
Thus some marked gap contains $y^*_v$ or $y^*_v-1$ at its switch
$v$ (Lemma~\ref{lem:wit}).

At each switch, the algorithm starts with weight one at every
index $0,\dots,K$. Weighted quantiles choose $O(n)$ menu points, with
each open gap carrying at most a $1/J$ fraction of the switch's
total weight. Here $J$ is the least power of two at least $32(n+1)$.
After rejection, double the weights in the marked gaps. Each
switch's total weight grows by a factor of at most $1+2/J$,
while the product of the weights of the true counts and their
nonnegative predecessors at least doubles. This comparison gives
$O(n\log(K+1))=O(n^2)$ trials (Lemma~\ref{lem:rounds}).
Section~\ref{sec:direct} gives an elementary implementation.
Section~\ref{sec:time} uses dynamic trees to simulate each trial and
balanced search trees to maintain the weights.

\paragraph{Prior work.}
Dohrau et al.\ proved $\mathrm{ARRIVAL}\in\mathrm{NP}\cap\mathrm{coNP}$
using switching-flow certificates and asked whether ARRIVAL lies
in $\mathrm{P}$~\cite{arrival}. Karthik C.\,S.\ introduced the total
search problem of finding a switching-flow certificate for the
answer and placed it in polynomial local search
(PLS)~\cite[Theorem~2]{karthik}.
G\"artner et al.\ proved
$\mathrm{ARRIVAL}\in\mathrm{UP}\cap\mathrm{coUP}$, placed that
search problem in continuous local search (CLS), and gave a
randomized algorithm with expected running time
$O(1.4143^N)$~\cite{cls}. Their
characterization of run profiles by last-used arcs is the starting
point for our last-exit criterion~\cite[Lemma~9]{cls}.
Fearnley et al.\ placed the search problem in
UniqueEOPL~\cite[Theorem~4]{fgmr}. A separate reduction of Fearnley
et al.\ gives NL-hardness~\cite[Theorem~5.1]{fgms}. Directed reachability
remains NL-hard at outdegree at most two, by replacing each adjacency
list by a chain with one exit per successor. On those inputs, the
reduction has at most two successors per switch. Copying a sole
successor to both labels gives the model used here.

The deterministic bound of G\"artner, Haslebacher and Hoang is
$2^{O(\sqrt N\log N)}$ for general instances. They also gave a
polynomial-time algorithm for terminating instances with a
constant-size feedback vertex set~\cite[Theorems~13 and~14]{ghh}.
Haslebacher gave a
$2^{O(k\log^2 N)}$-time algorithm on graphs of treewidth $k$
and related a multi-token generalization of ARRIVAL to approximate
fixed points of $\ell_1$-contractions~\cite{has}. Auger, Coucheney
and Duhaz\'e gave a polynomial-time algorithm for the rotor-walk
problem on tree-like multigraphs~\cite{acd}. G\"artner, Haslebacher
and Hoang gave one for ARRIVAL on ladders, whose distance levels
from the terminals have two vertices except that the final level
may have one~\cite{ghh26}. Ghorbani, Hoff and Mnich gave a
quasipolynomial-time algorithm for Multi-ARRIVAL on tree-like
multigraphs~\cite{ghm}. Ghorbani, Lopes and Mnich obtained a
deterministic $2^{O(N^{1/3}(\log N)^{2/3})}$-time bound for
unrestricted ARRIVAL~\cite[Theorem~1.1]{ghlm}.
Theorem~\ref{th:main} answers the question of Dohrau et al.

\paragraph{Input and model of computation.}\label{par:input-model}
For an ARRIVAL instance on $N\ge1$ vertices, number the vertices
from $0$ through $N-1$. Each vertex number occupies
$w_N=\max\{1,\lceil\log_2 N\rceil\}$ bits. List the origin and
destination, followed by the two successors of each vertex in
vertex order, with label $0$ before label $1$. Thus
$L=(2N+2)w_N$. Since this expression is strictly increasing in $N$,
one can read $L$ from the input length and recover $N$ by binary
search. For a terminating instance, number the switches from
$0$ through $n-1$ and encode $\top$ and $\bot$ as
$n$ and $n+1$. Its list consists of the origin and the two
successors of each switch, using $\lceil\log_2(n+2)\rceil$ bits
per field.

We use the logarithmic-cost random-access machine of Cook and
Reckhow~\cite{cr}. We use the term \emph{indexed bit operations}
for its time cost when arithmetic on data integers is performed
bit by bit. The data integers occupy blocks of bit cells, and
a constant number of index registers hold addresses of those cells.
On a terminating instance, the algorithms use polynomially
many cells in $n$, so addresses have $O(\log(n+2))$ bits. A bit access, including advancing an
address by one while scanning a block, costs $O(\log(n+2))$.
Array slots can be padded to a power of two, so locating a
record or an operand costs at most $O(\log^2(n+2))$ using shifts
and additions on addresses.

We call addition, subtraction, comparison, copying, and shifting
\emph{elementary operations}. If the operands and result use at most
$b$ bits with $b\ge\log_2(n+2)$, an elementary operation costs
$O(b\log(n+2))$ indexed bit operations. This includes locating a
constant number of operands and scanning or shifting their bit
blocks. For decision problems, a logarithmic-cost RAM time bound
$X\ge L$ implies a multitape Turing-machine time bound $O(X^2)$
by Cook and Reckhow's simulation~\cite[Theorem~2(a)(i)]{cr}.

\section{Terminating instances and the last-exit criterion}\label{sec:certificates}

\subsection{Reduction to a terminating instance}

\begin{definition}\label{def:terminating}
A \emph{terminating instance} consists of a set $V$ of $n\ge1$
switches, an origin $o\in V$, two distinct terminals $\top$ and
$\bot$ outside $V$, and successor maps
$s_0,s_1\colon V\to V\cup\{\top,\bot\}$. The directed graph
has the two labeled arcs out of each switch and no arcs out of
the terminals. Every switch must have a directed path to at least
one of the terminals.

The \emph{true run} starts at $o$, initially has zero departures
at each switch, uses the alternating rule of ARRIVAL, and stops
at the first terminal it reaches. The terminal $\top$ means success
and $\bot$ means failure.
\end{definition}

We use the two-terminal formulation of G\"artner, Haslebacher and
Hoang~\cite[Section~2]{ghh}. The reduction below uses the dead ends
of Dohrau et al.~\cite[Definition~3 and Lemma~3]{arrival}.

\begin{lemma}[Bounded runs]\label{lem:bounded}
The true run of a terminating instance with $n$ switches reaches a
terminal after at most $n2^n$ departures.
\end{lemma}
\begin{proof}
Suppose the token never reaches a terminal. Its walk is then
infinite, since each switch has an outgoing arc for either parity.
Some switch is visited infinitely often. It departs along both
of its labeled arcs infinitely often, so both successors are visited
infinitely often. Applying this reasoning along a directed path
from that switch to a terminal forces a visit to the terminal, a
contradiction.

Before each departure the state comprises the current switch and
the parity of the departure count at each of the $n$ switches.
These data determine the next step and give at most $n2^n$
possible states, as in the state-count argument of Dohrau et
al.~\cite[Theorem~1]{arrival}. If a state occurred twice before
a departure, the deterministic walk would repeat the intervening
steps forever.
Since the walk reaches a terminal, each departure starts from a
distinct state.
\end{proof}

\begin{lemma}[Reduction]\label{lem:reduction}
Given the successor lists of an ARRIVAL instance on $N$ vertices,
one can answer the instance directly or construct a terminating
instance with $1\le n\le N-1$ switches in $O(N)$ elementary
operations on $O(\log(N+2))$-bit integers. If a reduced instance is
constructed, its true run reaches $\top$ if and only if the original
run reaches $d$.
\end{lemma}
\begin{proof}
If $o=d$, answer yes. Otherwise use breadth-first search from $d$
in the reversed graph to find the set $S$ of vertices with a
directed path to $d$, including $d$ itself. If $o\notin S$, answer
no. In the remaining case, $o\in S\setminus\{d\}$, so the set
$S\setminus\{d\}$ has between $1$ and $N-1$ vertices. Use these
vertices as the switches of the reduced instance. For each such
switch $v$ and label $b\in\{0,1\}$, set its successor to
\[
 s'_b(v)=
 \begin{cases}
  s_b(v), & s_b(v)\in S\setminus\{d\},\\
  \top, & s_b(v)=d,\\
  \bot, & s_b(v)\notin S .
 \end{cases}
\]
For each retained switch, a path to $d$ truncated at its first
visit to $d$ stays in $S$ and becomes a path to $\top$.
Thus the reduced instance satisfies the path condition.

While the original token stays in $S\setminus\{d\}$, the two
tokens visit the same switches and have the same departure counts
there. This holds initially, and at each step the equal counts
make the tokens choose the same label. On the first step to $d$
or out of $S$, the reduced token reaches $\top$ or $\bot$,
respectively. Such a step must occur by Lemma~\ref{lem:bounded}
applied to the reduced instance. In the second case the original
token has entered a vertex with no path to $d$, so it can never
reach $d$.

The reversed lists contain $2N$ entries. Building them takes one
scan of the successors, and the search scans each reached vertex's
list once. A scan assigns new indices to the retained switches,
and a pass over their successors applies the displayed rule.
Thus all work is linear in $N$ in the stated elementary operations.
\end{proof}

Fix a terminating instance for the rest of the proof. Write $t^*$
for the terminal reached by the true run and $y^*=(y^*_v)_{v\in V}$
for its departure counts. Choose an integer $K>\max_{v\in V}y^*_v$.
The choice $K=n2^n+1$ depends only on the size of the instance and
satisfies this inequality by Lemma~\ref{lem:bounded}. Set
$B=\lceil\log_2(K+2)\rceil$, so every integer from $0$ through
$K+1$ fits in $B$ bits. Corollary~\ref{cor:distance} supplies another
choice of $K$ in terms of directed distances to the terminals.

\subsection{Departure words and arrival counts}

For trial walks, add a third terminal $\omega$, distinct from the
ordinary terminals $\top,\bot$. Let $Z=\{\top,\bot,\omega\}$ and
set $s_2(v)=\omega$ for every switch $v$. We call $\omega$ the
\emph{overflow terminal}.

\begin{definition}\label{def:words}
A \emph{departure word} $\sigma_v$ at switch $v$ is a finite word
of length $\ell_v\ge0$ over $\{0,1,2\}$. Its letter in position
$i$ is $\sigma_v(i)$, for $1\le i\le\ell_v$.
For a word system $\sigma=(\sigma_v)_{v\in V}$, the walk
$\W(\sigma)$ starts at $o$ with all departure counters $c_v=0$.
If the token stands at a switch $v$ with $c_v<\ell_v$, it
reads the letter $b=\sigma_v(c_v+1)$, increases $c_v$ by one,
and moves to $s_b(v)$. If $c_v=\ell_v$, it gets stuck at $v$
and halts. On reaching a terminal $t\in Z$, the walk stops
and gives the terminal $t$ and its \emph{departure vector}
$c=(c_v)_{v\in V}$. Each departure consumes one letter, so this
walk halts after at most $\sum_v\ell_v$ departures.
\end{definition}

Write $\alpha=0101\cdots$ for the infinite alternating word and
$\alpha^K$ for its first $K$ letters followed by the letter $2$.
We write $\W(\alpha^K)$ for the walk with this word at every
switch. It agrees with the true run because each departure of
the true run uses one of the first $K$ letters at its switch.
Each word used in a trial ends in $2$, so exhausting a trial word
sends the token to $\omega$. Every trial therefore halts at a terminal.

For an integer $0\le z\le\ell_v$, let $N_b(\sigma_v,z)$ be the
number of occurrences of $b$ in the first $z$ letters of
$\sigma_v$. In particular, $N_b(\sigma_v,0)=0$. For a proposed
vector $y$ of integers with $0\le y_v\le\ell_v$, define
\[
 I_\sigma(y,u)
  =\sum_{v\in V}\ \sum_{\substack{b\in\{0,1,2\}\\s_b(v)=u}}
            N_b(\sigma_v,y_v)
 \qquad (u\in V\cup Z).
\]
This is the number of arrivals that would result at $u$ if exactly
the prescribed prefixes were used. If two labels lead to the same
vertex, each contributes its own count.

\begin{definition}\label{def:balanced}
For a word system $\sigma$, a proposed vector $y$ as above, and
$t\in Z$, the pair $(y,t)$ is \emph{balanced} for $\sigma$ if
\[
 y_v=I_\sigma(y,v)+\ind{v=o}\quad(v\in V),
 \qquad
 I_\sigma(y,u)=\ind{u=t}\quad(u\in Z).
\]
The switch equation counts one departure per arrival, with an
extra departure for the initial placement at $o$. The terminal
equation prescribes a single arrival, at $t$.

The \emph{last-exit graph} $G_\sigma(y)$ has vertex set $V\cup Z$.
Each switch $v$ with $y_v>0$ has one outgoing arc, of label
$\sigma_v(y_v)$ and head $s_{\sigma_v(y_v)}(v)$. Switches with
$y_v=0$ and terminals have no outgoing arcs.
\end{definition}

\subsection{The last-exit criterion}

Balance alone can allow extra departures. For example, take one
switch $o$ with $s_0(o)=o$, $s_1(o)=\top$, and word $10$.
The proposed count $y_o=2$ is balanced for terminal $\top$. Its
prefix prescribes one arrival at $\top$ and one return to $o$.
The actual walk reaches $\top$ after its first departure.
The last-exit graph of the proposed count has a loop at $o$.

\begin{lemma}[Last-exit criterion]\label{lem:last}
Fix a word system $\sigma$, a terminal $t\in Z$, and a vector
$y$ of integers with $0\le y_v\le\ell_v$ for all $v\in V$.
Then $\W(\sigma)$ reaches $t$ with departure vector $y$ if and
only if $(y,t)$ is balanced for $\sigma$ and $G_\sigma(y)$ is
acyclic.
\end{lemma}
\begin{proof}
We adapt the last-used-arc characterization of G\"artner et
al.~\cite[Lemma~9]{cls} to finite departure words.

\emph{Necessity.}
If the walk reaches $t$ with counts $y$, its arrivals are exactly
$I_\sigma(y,u)$ at every vertex $u$. Every visit to a switch is
followed by a departure, including the initial visit to $o$.
The only terminal arrival is the final one at $t$. This gives
both balance equations.

For $y_v>0$, let $\tau_v$ be the step of the last departure
from $v$. If that departure enters a switch $u$, the token
must depart from $u$ at a later step. Hence $y_u>0$ and
$\tau_u>\tau_v$. A directed cycle of $G_\sigma(y)$ could
contain only switches, since terminals have no outgoing arcs.
The strict increase of $\tau$ along every arc between switches
rules out such a cycle.

\emph{Balance gives the terminal and bounds the counts.}
Suppose $(y,t)$ is balanced and run $\W(\sigma)$ from $o$.
Assume there is a first time when the token stands at a switch
$v$ whose departure counter equals $y_v$. By that time every
switch has used at most its prescribed prefix. Using a further
letter would first require standing at its switch with the
prescribed count already reached. The number of arrivals at $v$
so far is therefore at most $I_\sigma(y,v)$. Including the
current visit, there have been $y_v+1$ visits to $v$, even if
$y_v=0$. This gives the contradiction
\[
       y_v+1\le I_\sigma(y,v)+\ind{v=o}=y_v.
\]

Thus each occupied switch has a counter strictly below its
prescribed count, and throughout the walk all counters are at
most their prescribed counts. The occupied switch has an unused
letter because $y_v\le\ell_v$. There can be at most $\sum_v y_v$
departures. The walk must therefore reach a terminal. An arrival
at any terminal $u$ uses a letter within a prescribed prefix, so
$I_\sigma(y,u)\ge1$. The terminal balance equation forces $u=t$.
Let $x$ be the resulting departure vector. We have $x\le y$
componentwise.

\emph{Acyclicity makes the bounds exact.}
The pair $(x,t)$ is balanced by necessity. For any vertex $u$,
$I_\sigma(y,u)-I_\sigma(x,u)$ counts the arrivals prescribed by
the unused letters in positions $x_v+1,\ldots,y_v$ at all
switches $v$. Subtracting the two sets of balance equations
shows that this difference equals $y_u-x_u$ at switches and
zero at terminals.

Let $U=\{v\in V:x_v<y_v\}$. If $v\in U$, the letter
$\sigma_v(y_v)$ is one of the unused letters. Its head $u$
therefore has $I_\sigma(y,u)-I_\sigma(x,u)\ge1$. Hence $u$
is a switch and $x_u<y_u$, so $u\in U$. Thus every vertex of
$U$ has its last-exit arc inside $U$. If $U$ were nonempty,
following those arcs would produce a directed cycle in the
finite set $U$, contrary to acyclicity. Therefore $U$ is empty
and $x=y$.
\end{proof}

The criterion depends only on the label counts and last letters
of the prescribed prefixes. This lets us compare walks that use
different words on the same graph.

\begin{corollary}[Transfer]\label{cor:transfer}
Let $\sigma$ and $\sigma'$ be word systems with the same
labeled successor maps and origin. Suppose $\W(\sigma)$ reaches
$t$ with departure vector $y$. At every switch $v$, assume the prefix of
length $y_v$ exists in $\sigma'_v$ and has the same counts of
each label as the prefix of length $y_v$ in $\sigma_v$. If
$y_v>0$, also assume the two prefixes have the same last letter.
Then $\W(\sigma')$ reaches $t$ with departure vector $y$.
\end{corollary}
\begin{proof}
The matching label counts give
$I_\sigma(y,u)=I_{\sigma'}(y,u)$ at every vertex $u$.
The matching last letters give $G_\sigma(y)=G_{\sigma'}(y)$.
By Lemma~\ref{lem:last} applied to $\sigma$, it follows that
$(y,t)$ is balanced for $\sigma'$ and $G_{\sigma'}(y)$ is acyclic.
Applying the lemma to $\sigma'$ gives the claimed walk.
\end{proof}

\section{A direct polynomial-time algorithm}\label{sec:direct}

\subsection{Menus and sorted words}\label{sec:witness}
Use the cutoff $K$ from Section~\ref{sec:certificates}, so
$K>\max_v y^*_v$. For each integer $0\le z\le K$, let
$P(z)=\lceil z/2\rceil$, the number of zeros in the length-$z$
prefix of the alternating word. A \emph{menu} is a subset
$M\subseteq\{0,\ldots,K\}$ containing $0$ and $K$. Consecutive
menu points $a<b$ delimit the block of letter positions
$a+1,\ldots,b$. The \emph{open gap} $(a,b)$ consists of the
integer prefix lengths $a+1,\ldots,b-1$.

To form the \emph{sorted word} $\sigma^M$, rearrange each block
of $\alpha^K$ so that its zeros come first. There are
$P(b)-P(a)$ zeros followed by $(b-a)-(P(b)-P(a))$ ones in
that block. The last letter, in position $K+1$, is the overflow
letter $2$. Let $P_M(z)=N_0(\sigma^M,z)$ for $0\le z\le K$.
If consecutive menu points $a<b$ satisfy $a\le z\le b$, the
completed blocks contribute $P(a)$ zeros. Within the next $z-a$
positions, the zeros come first, up to the block's total of
$P(b)-P(a)$ zeros. Thus
\begin{equation}\label{eq:sorted-prefix}
 P_M(z)=P(a)+\min\{z-a,\,P(b)-P(a)\}.
\end{equation}
Thus $P_M(z)=P(z)$ at every menu point. The prefix of length $z$
contains $z-P_M(z)$ ones and no overflow letter. The full menu
$\{0,\ldots,K\}$ gives singleton blocks and reproduces $\alpha^K$.

\begin{lemma}[Refinement inequality]\label{lem:refine}
If $M\subseteq M'$ are menus, then for every integer $0\le z\le K$,
\begin{equation}\label{eq:refinement}
 P(z)\le P_{M'}(z)\le P_M(z).
\end{equation}
\end{lemma}
\begin{proof}
Choose consecutive points $a<b$ of $M$ with $a\le z\le b$.
Both endpoints are in $M'$. The refined word contains $P(a)$
zeros up to position $a$ and $P(b)-P(a)$ zeros in positions
$a+1,\ldots,b$. The first $z-a$ positions of that block can
contain at most $\min\{z-a,P(b)-P(a)\}$ of its zeros.
Equation~\eqref{eq:sorted-prefix} shows that the coarser sorted
word attains this upper bound. This proves $P_{M'}(z)\le P_M(z)$.
Apply the same inequality to $M'$ and the full menu to get
$P(z)\le P_{M'}(z)$.
\end{proof}

\subsection{The trial and its acceptance test}\label{sec:trials}
Choose a menu $M_v$ for each switch $v$. A trial starts at $o$
with all counters zero and uses the departure words
$\sigma^{M_v}$. Each word ends with the overflow letter, so the
walk halts at a terminal by Section~\ref{sec:certificates}.
It consumes at most $K$ ordinary letters at each switch and
at most one overflow letter in total. Thus the trial reaches
a terminal $t\in Z$ with a departure vector $y$ after at most
$nK+1$ departures.

For an integer count $0\le c\le K+1$, define the set of inspected indices
\[
  \mathcal I(c)=\{c-1,c\}\cap\{0,\ldots,K\}.
\]
At switch $v$, compare $P_{M_v}(z)$ with $P(z)$ for every
$z\in\mathcal I(y_v)$. A disagreement must occur strictly inside
a gap because the two counts agree at menu points. Mark the gap
containing each disagreement. At most two distinct gaps are marked
at a switch. A trial accepts if $t\in\{\top,\bot\}$ and no gap is
marked. In every other case the trial is \emph{rejected}.
In particular, an accepted trial may report $\bot$.

We will use the following observation for comparing any two sorted
words. If their zero counts agree at all indices in $\mathcal I(c)$,
then their length-$c$ prefixes have the same counts of every label
and, if $c>0$, the same last label. For $1\le c\le K$, agreement at
$c$ fixes the counts of zeros and ones. The difference between the
zero counts at $c$ and $c-1$ is one if the last label is $0$ and zero
if it is $1$. For $c=0$, both prefixes are empty. For $c=K+1$,
both prefixes are whole words with $P(K)$ zeros, $K-P(K)$ ones,
and a final $2$. The observation applies to $\alpha^K$ because
it is the sorted word for the full menu.

\begin{lemma}[Accepted trials are correct]\label{lem:accept}
If a trial accepts, then $t=t^*$ and $y=y^*$.
\end{lemma}
\begin{proof}
Every inspected comparison agrees, since no gap is marked.
Apply the observation at each switch with $c=y_v$ to compare
the trial word with $\alpha^K$. Their length-$y_v$ prefixes have
the same label counts and the same last label whenever $y_v>0$.
Corollary~\ref{cor:transfer} gives terminal $t$ and counts $y$
for $\W(\alpha^K)$. This is the true run.
\end{proof}

\begin{example}\label{ex:two-switch}
Take switches $u,v$ and origin $u$. From either switch, label $0$
leads to the other. Label $1$ leads from $u$ to $\top$ and from $v$
to $\bot$. The true walk is $u\to v\to u\to\top$.

For $K=9$, choose $M_u=\{0,4,9\}$ and $M_v=\{0,2,9\}$. The first
blocks are $0011$ at $u$ and $01$ at $v$. The trial takes the walk
$u\to v\to u\to v\to\bot$ and inspects lengths $1$ and $2$ at both
switches. Only the inspection at length $2$ at $u$ disagrees. The
sorted prefix $00$ has two zeros and the alternating prefix $01$
has one. The trial is rejected and marks $(0,4)$ at $u$, which
contains the true count $2$ and its predecessor $1$.

Inserting the true indices gives $M'_u=\{0,1,2,4,9\}$ and
$M'_v=\{0,1,2,9\}$. The refined walk again takes
$u\to v\to u\to\top$.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Walk & First two letters at $u$ & Departure counts at $(u,v)$ & Terminal\\
\midrule
True & $01$ & $(2,1)$ & $\top$ (success)\\
Rejected trial & $00$ & $(2,2)$ & $\bot$ (failure)\\
Refined & $01$ & $(2,1)$ & $\top$ (success)\\
\bottomrule
\end{tabular}
\end{center}

The refined trial passes the test. It reaches $\top$, and all
its inspected lengths are menu points. These menus illustrate
the test. The search below chooses its menus by weighted quantiles.
\end{example}

\subsection{Why a rejected trial identifies a useful gap}

The trial marks gaps using its own counts $y$. The next lemma
relates these gaps to $y^*$.

\begin{lemma}[Common refinement]\label{lem:wit}
For any choice of menus, a rejected trial marks a gap at some switch
$v$ that contains an index of $\mathcal I(y^*_v)$.
\end{lemma}
\begin{proof}
Suppose a trial is rejected with terminal $t$ and counts $y$,
but every marked gap at each switch $v$ avoids
$\mathcal I(y^*_v)$. For the proof, refine the menus by inserting
these true indices, defining
\[
   M'_v=M_v\cup\mathcal I(y^*_v).
\]
We compare both the true run and the rejected trial with the
single walk on the refined words (Figure~\ref{fig:common-refinement}).

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[
  outcome/.style={draw, rounded corners=2pt, align=center, inner sep=6pt,
    minimum width=34mm, fill=black!4},
  reason/.style={font=\small, align=center, inner sep=2pt},
  transfer/.style={-{Stealth[length=2.4mm]}, semithick}
]
\node[outcome] (true) at (-3.45,2.1) {True walk\\$(t^*,y^*)$};
\node[outcome] (trial) at (3.45,2.1) {Rejected trial\\$(t,y)$};
\node[outcome,minimum width=46mm] (refined) at (0,0)
  {One walk on the refined menus $M'$};
\draw[transfer] (true.south) -- (refined.north west);
\draw[transfer] (trial.south) -- (refined.north east);
\node[reason,anchor=east] at (-3.45,0.88)
  {True indices\\become menu points};
\node[reason,anchor=west] at (3.45,0.88)
  {No marked gap\\is split};
\end{tikzpicture}
\captionof{figure}{If no marked gap contains a true index, both
outcomes transfer to the same refined walk. Determinism makes the
outcomes equal.}
\label{fig:common-refinement}
\end{minipage}
\par\medskip

\emph{The true run transfers to the refined words.}
Every index of $\mathcal I(y^*_v)$ is a point of $M'_v$.
At these indices the refined word and the alternating word both
have zero count $P(z)$. The prefix observation and
Corollary~\ref{cor:transfer} therefore give terminal $t^*$ and
counts $y^*$ for the refined walk.

\emph{The rejected trial also transfers to the refined words.}
At an inspected index $z\in\mathcal I(y_v)$, consider two cases.
If $P_{M_v}(z)\ne P(z)$, the trial marked the gap containing
$z$. Our assumption ensures that this gap has the same
consecutive endpoints in $M'_v$, since none of the added
indices is in its interior. Equation~\eqref{eq:sorted-prefix}
then gives $P_{M'_v}(z)=P_{M_v}(z)$. If $P_{M_v}(z)=P(z)$,
the refinement inequality gives
\[
       P(z)\le P_{M'_v}(z)\le P_{M_v}(z)=P(z).
\]
Thus the refined and original trial words agree at every index
in $\mathcal I(y_v)$. The prefix observation applies even to
the overflow count $y_v=K+1$. Corollary~\ref{cor:transfer}
now gives terminal $t$ and counts $y$ for the refined walk.

\emph{These conclusions force acceptance.}
The refined walk is deterministic, so $t=t^*$ and $y=y^*$.
In particular $t$ is ordinary. The inspected indices of the
original trial are now all points of the refined menus. For
each of these indices $z$, we have
$P_{M_v}(z)=P_{M'_v}(z)=P(z)$. Thus the original trial marked
no gap and met the acceptance test, a contradiction.
\end{proof}

\subsection{Choosing menus by weighted quantiles}\label{sec:menus}
For each switch $v$ and each integer $0\le z\le K$, start with
weight $w_v(z)=1$. Write
\[
 F_v(z)=\sum_{i=0}^{z} w_v(i),\qquad W_v=F_v(K).
\]
Let $J$ be the least power of two at least $32(n+1)$.

\par\medskip
\begingroup
\setlength{\fboxsep}{9pt}
\noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\textbf{One round of the weighted quantile search}
\begin{enumerate}
\setlength{\itemsep}{3pt}
\item \textbf{Choose menus.} At each switch $v$, include $0$, $K$,
and the least $z$ with $F_v(z)\ge jW_v/J$ for each
$j=1,\dots,J-1$. Keep each index once.
\item \textbf{Simulate.} Start at $o$ with all counters zero and
use the sorted words to obtain $t$ and $y$. Mark gaps by the
prefix comparisons in Section~\ref{sec:trials}.
\item \textbf{Test acceptance.} If $t$ is $\top$ or $\bot$ and no
gap is marked, return $(t,y)$. Otherwise the trial is rejected.
\item \textbf{Update.} At each switch, double the weight of each
index strictly inside a marked gap, once per index. Repeat from
Step~1.
\end{enumerate}
\end{minipage}}%
\par
\endgroup
\medskip

This is a multiplicative-weights search~\cite{ahk}. The
implementation below stores entire intervals of equal weight.

\begin{lemma}[Weighted quantile search]\label{lem:rounds}
\begin{enumerate}
\item[(a)] At the start of every round, every open gap of the
menu at $v$ has weight at most $W_v/J$.
\item[(b)] The search returns $(t^*,y^*)$ after at most
$\lfloor4n\log_2(K+1)\rfloor+1$ trials.
\item[(c)] Every weight is a power of two. Throughout the search,
$W_v<(K+1)^2<2^{2B}$ for every $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(a) Weight of a gap.}
The weight strictly inside a gap $(a,b)$ is
$F_v(b-1)-F_v(a)$. If this difference exceeded $W_v/J$, some
multiple $jW_v/J$ would satisfy
\[
             F_v(a)<jW_v/J\le F_v(b-1).
\]
The bounds $0<F_v(a)$ and $F_v(b-1)<W_v$ ensure $1\le j<J$.
The least index whose cumulative weight reaches this multiple
then lies in $\{a+1,\ldots,b-1\}$. Step~1 would have put it in
the menu, contrary to the choice of consecutive points $a,b$.

\emph{(b) Number of rejections.}
At any switch, a rejected trial marks at most two gaps. By (a),
the update adds at most $2W_v/J$ to the current total $W_v$.
Thus after $T$ rejections each total is at most
$(K+1)(1+2/J)^T$, since its initial value is $K+1$.

Call $(v,z)$ a witness pair if $z\in\mathcal I(y^*_v)$.
There are at most $2n$ witness pairs. Their weights start at $1$.
By Lemma~\ref{lem:wit}, each rejection doubles at least one
witness weight, and all other weights are nondecreasing. Hence,
using current weights after $T$ rejections,
\[
  2^T
  \le \prod_{(v,z)\,\text{a witness pair}} w_v(z)
  \le \bigl((K+1)(1+2/J)^T\bigr)^{2n}.
\]
Taking base-two logarithms gives
\[
    T\le 2n\log_2(K+1)+2nT\log_2(1+2/J).
\]
The coefficient of $T$ on the right is at most $4n/(J\ln 2)<1/2$,
using $\log_2(1+x)\le x/\ln 2$ and $J\ge32(n+1)$. Thus
$T\le4n\log_2(K+1)$ for every initial sequence of rejections.
Each trial terminates, so the search must accept within the stated
number of rounds. Lemma~\ref{lem:accept} identifies the accepted
outcome.

\emph{(c) Size of the weights.}
Starting from one, the weights remain powers of two because
the only update is doubling. The bound on $W_v$ after $T$
rejections and the bound on $T$ from (b) give
\[
 \log_2 W_v
 \le \log_2(K+1)+T\log_2(1+2/J)
 \le \Bigl(1+\frac{8n}{J\ln 2}\Bigr)\log_2(K+1)
 <2\log_2(K+1).
\]
Since $K+1<K+2\le2^B$, we have $W_v<(K+1)^2<2^{2B}$.
\end{proof}

\subsection{An elementary implementation}\label{sec:elementary}
A menu has at most $J+1$ points and hence at most $J$ blocks.
Represent each block by a run of zeros and a run of ones, omitting
any run of length zero. Append a run of length one for the
overflow letter. Here a run is a stored segment of equal labels,
so consecutive runs may have the same label. Each run is stored
by its label and its length in binary. The total number of runs
over all switches in a trial satisfies
\[
              R\le 2nJ+n.
\]

\paragraph{Simulating a trial.}
At each switch, keep its departure counter, the run containing
the next unused letter, and the number of letters remaining in
that run. At the start of a batch, every current run has positive
remaining length. Form a trace from the token's current position
by following the successors indicated by these current runs,
leaving the counters and run pointers fixed. Stop the trace at
a terminal or at the first repeated switch. This uses $O(n)$
elementary operations. A switch-indexed array stores first positions
in the trace and a batch number to distinguish the current trace
from earlier ones.

\begin{itemize}
\item If the trace reaches a terminal, its switches are all
distinct. The actual walk can take one departure at each of them,
in the traced order, using its currently available letter.
Increase those counters by one and return the terminal and all
the counters.
\item If the trace repeats a switch, the trace consists of a
path into a directed cycle. Here the initial path excludes the
cycle entry and may be empty. Take one departure at each switch
on the initial path in order. Let $r\ge1$ be the minimum
remaining run length of the cycle switches at the start of the
batch. The initial path has used no letters at those switches,
so the actual walk can make $r$ full laps using only their current
runs. A run may be exhausted on the last lap, after its last
departure in the batch. The token ends at the cycle entry.
Increase the counters and decrease the remaining lengths by
one on the initial path and by $r$ on the cycle. Advance the
run pointer at each switch whose run was exhausted, including
those on the initial path.
\end{itemize}

Every run used in a cycle batch has a switch as its successor.
In particular, each such run precedes the final overflow run
and has a next run if exhausted. At least one cycle run is
exhausted by the choice of $r$. Since an exhausted run is
removed from further use and the $n$ overflow runs are never
used in a cycle batch, there are at most $R-n$ cycle batches
and one final terminal batch. Each batch traces and updates
at most $n$ switches. The simulation therefore takes
$O(n(R+1))$ elementary operations. A switch's counter and
remaining run length are at most $K+1$ and fit in $B$ bits.

\paragraph{Storing weights and computing quantiles.}
For each switch, store a partition of the integer indices
$0,\ldots,K$ by half-open intervals of constant weight.
The interval $[c,c')$ represents $c,c+1,\ldots,c'-1$ and
stores the exponent $g$ of the weight $2^g$ of each of those
indices. Initially the partition is the single interval $[0,K+1)$
with exponent zero. To update a marked gap $(a,b)$, split at
$a+1$ and $b$ where necessary and raise by one the exponent of
each interval in $[a+1,b)$. This updates exactly the interior
of the gap. Process each marked gap once. Distinct gaps have
disjoint interiors, and each gap adds at most two boundaries.
After $T$ rejected trials, there are thus at most $1+4T$ intervals
per switch.

A scan gives $W_v$ by adding $(c'-c)2^g$ for each interval.
For $j=1,\ldots,J-1$, the least index with $F_v(z)\ge jW_v/J$
is the least index with $F_v(z)\ge q_j$, where
$q_j=\lceil jW_v/J\rceil$. Compute $q_j$ by adding $J-1$ to
$jW_v$ and right-shifting by $\log_2 J$. The products $jW_v$
are generated by repeated addition, and the ranks $q_j$ are
nondecreasing.

Locate all the ranks in one forward scan. If $[c,c')$ has
weight per index $2^g$ and the cumulative weight before $c$
is $C$, this interval contains the rank $q_j$ precisely when
$C<q_j\le C+(c'-c)2^g$. The selected index is
\begin{equation}\label{eq:quantile-offset}
          c+\left\lfloor\frac{q_j-C-1}{2^g}\right\rfloor .
\end{equation}
Indeed, the cumulative weight at $c+i$ is $C+(i+1)2^g$, so this
is the first index to reach the rank. Division by $2^g$ is a
shift. The scan processes each rank once and moves forward
through the interval list. It emits the menu points in
nondecreasing order, so repeated points can be discarded as
they are found. Including the total-weight scan and the
updates of at most two gaps, the work per switch per trial is
$O(1+T+J)$ elementary operations.

\begin{theorem}[Elementary algorithm]\label{th:elementary}
For a terminating instance with $n\ge1$ switches, the elementary
implementation of the weighted quantile search with $K=n2^n+1$
returns $t^*$ and $y^*$ in $O(n^6\log(n+2))$ indexed bit operations.
In particular, $\mathrm{ARRIVAL}\in\mathrm{P}$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:rounds} proves correctness and bounds the number
of trials. With the stated $K$ we have
$B=O(n)$, $J=O(n)$, $T=O(n^2)$, and $R=O(n^2)$.
The simulation takes $O(n(R+1))$ elementary operations per
trial. The menus and updates take $O(n(1+T+J))$. A scan of each
menu also suffices to build its run list and locate its at most
two inspected indices. The total per trial is $O(n^3)$.

Run lengths and departure counters fit in $B$ bits. Menu
indices, interval endpoints, and batch numbers use
$O(B+\log(n+2))$ bits. By Lemma~\ref{lem:rounds}(c), weights and
cumulative totals use at most $2B$ bits, and forming $jW_v$
and rounding its quotient requires $O(B+\log J)$ bits. The
algorithm stores $O(n(1+T))$ weight intervals and $O(nJ)$ menu
points and runs. The number of stored bits is polynomial in
$n$, so addresses use $O(\log(n+2))$ bits. Section~\ref{sec:intro}
therefore gives $O(n\log(n+2))$ indexed bit operations per
elementary operation. Multiplying the per-operation, per-trial,
and trial-count bounds gives $O(n^6\log(n+2))$. This includes
initializing the weights and writing the $n$ binary counts and
the terminal. Lemma~\ref{lem:reduction} gives the same
polynomial-time conclusion for the original decision problem.
\end{proof}

\section{An \texorpdfstring{\(O(L^5)\)}{O(L\string^5)} implementation}\label{sec:time}

We use two data structures to implement the search of
Section~\ref{sec:direct}. A link/cut tree simulates a trial by
charging many departures to a root path at once. A balanced search
tree finds menu points and doubles weights without scanning the
whole partition into intervals.

\subsection{Accelerating a trial}
\begin{lemma}[Run-length simulation]\label{lem:tree}
Given the run lists for a trial, with $R$ runs in total, one can
return its terminal and all departure counts in
$O((R+n)\log(n+2))$ elementary operations on integers of
$O(B+\log(R+n+2))$ bits.
\end{lemma}
\begin{proof}
\emph{The successor graph and its forest representation.}
For each switch, the label of its current run specifies an outgoing
arc. During initialization and arc replacement we also allow switches
whose outgoing arc is temporarily absent. In any such graph, following
successors leads either to a vertex with no outgoing arc or to a
directed cycle. The two ends of any arc lead to the same vertex or
cycle, so each weakly connected component has a unique such endpoint
or cycle.

In a component that leads to a vertex with no outgoing arc, keep all
arcs in a tree rooted at that vertex. In a cyclic component, omit one
cycle arc $h\to x$ and record its head $x$ at $h$. All remaining arcs
lead toward $h$ and form a tree rooted there. In both cases the parent
of a nonroot vertex is its current successor. A root has a successor
exactly when it has a recorded omitted arc. The cycle consists of the
tree path from $x$ to $h$ followed by $h\to x$. This includes a
self-loop, for which the tree path consists just of $h=x$.

\emph{Tree operations and stored values.}
Use the link/cut trees of Sleator and Tarjan~\cite{st}, in the
vertex-cost version of~\cite[Section~6]{st85}. On a forest of
$n+3$ vertices, the following operations take $O(\log(n+2))$
amortized time measured in elementary operations on the stored
integers.
\begin{itemize}
\item find the root of a vertex or read its value,
\item cut a vertex from its parent or link a root below a vertex
in a different tree,
\item add a constant to all values along a path from a vertex
to its root, or find a vertex of minimum value on that path.
\end{itemize}
A root path includes both endpoints. The vertex value at a switch
is the number of letters remaining in its current run, except while
exhausted runs are being processed. Give each terminal the initial
value $K+2$. Keep the current successor of each switch in an array,
with a separate record at each root for any omitted arc. To add
$\delta$ to the value at a nonroot vertex $u$ alone, add $\delta$
on the root path of $u$ and then add $-\delta$ on the root path of
its parent, read from the successor array. The two paths differ
only at $u$. At a root, a single root-path addition changes just
that vertex.

\emph{Simulating a batch of departures.}
At the start of a batch, the token is at a switch $p$ and every
current run has positive remaining length. Find the root of $p$
and subtract $1$ from the values on the root path of $p$. Each
switch on the path is visited once in this part of the batch, so
its next letter suffices for the corresponding departure.

If the root is a terminal, the path takes the token there and the
trial stops. The subtraction also changes the terminal's value,
which plays no role in recovering the departure counts.

Otherwise the root $h$ has an omitted arc $h\to x$. The token
follows the tree path from $p$ to $h$ and then traverses $h\to x$.
The subtraction includes the departure from $h$, so the token is
now at $x$. This also applies when $p$ is on the cycle. Each full
lap from $x$ uses one letter at each switch on the root path of
$x$. Let $r$ be the minimum value on that path \emph{after} the
first subtraction. The token can make $r$ full laps with the same
runs, since each cycle switch has at least $r$ letters left.
Subtract $r$ on the root path of $x$. The token is again at $x$,
and at least one cycle run is exhausted. If $r=0$, a cycle run was
already exhausted and the token takes no further departures in
this batch.

Figure~\ref{fig:cycle-paths} shows the two root paths in a cyclic batch.

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[
  switch/.style={circle, draw, fill=white, inner sep=0pt, minimum size=6.4mm},
  used/.style={-{Stealth[length=2.4mm]}, line width=1.05pt, draw=blue!55!black},
  unused/.style={-{Stealth[length=2mm]}, draw=black!48},
  stored/.style={-{Stealth[length=2.3mm]}, dashed, semithick},
  x=1cm,y=1cm
]
\foreach \offset/\heading/\entrystyle/\cyclestyle in {
    0/{(a) Initial departures}/used/unused,
    6.8/{(b) Full laps}/unused/used} {
  \begin{scope}[xshift=\offset cm]
  \node[font=\small\bfseries] at (1.75,2.0) {\heading};
  \node[switch] (p) at (0.63,1.16) {$p$};
  \node[switch] (x) at (0,0) {$x$};
  \node[switch] (a) at (1.75,0) {$a$};
  \node[switch] (h) at (3.5,0) {$h$};
  \draw[\entrystyle] (p) -- (a);
  \draw[\cyclestyle] (x) -- (a);
  \draw[used] (a) -- (h);
  \draw[stored] (h) to[bend left=32] (x);
  \end{scope}
}
\node[font=\small] at (1.75,-1.12) {Subtract $1$ on the root path of $p$.};
\node[font=\small] at (8.55,-1.12) {Subtract $r$ on the root path of $x$.};
\end{tikzpicture}
\captionof{figure}{A cyclic batch. Here $a$ is the first cycle vertex
on the root path of $p$. The bold solid arrows trace the path charged
in each panel. The dashed arrow $h\to x$ is the stored arc. The walk
traverses it after the initial path and after the tree path of each
full lap. A drawn segment of a root path may stand for several tree
arcs.}
\label{fig:cycle-paths}
\end{minipage}
\par\medskip

The represented successor graph stays fixed during the batch.
A switch whose run is exhausted has already made its last
departure for the batch. Thus every departure uses the letter
specified by the run at the start of the batch, and run pointers
can be advanced after the last departure of the batch.

For example, take the four switches drawn in
Figure~\ref{fig:cycle-paths} with remaining lengths $1,3,3,2$ at
$p,x,a,h$, respectively. The walk $p\to a\to h\to x$ leaves
lengths $0,3,2,1$. The minimum on the cycle is now $r=1$, and the
lap $x\to a\to h\to x$ leaves lengths $0,2,1,0$. The exhausted
runs are at $p$ and $h$.

\emph{Finding the exhausted runs.}
After a cyclic batch, the values are nonnegative, and only
switches on the root paths of $p$ and $x$ can have value zero.
Before changing any arcs, repeatedly find a minimum on each of
these paths. If it is zero, record a switch attaining the minimum
and set its value to $K+2$ by the point update above. This lets
the search find any remaining zeros, including when the two paths
overlap. Stop searching a path once its minimum is positive.
There is one successful search per exhausted run and one final
search per path.

Every recorded switch has a next run. Its old successor is on
one of the two paths or is $x$, and in particular is a switch,
whereas the overflow run leads to $\omega$. Process the recorded
switches in any order. For each one, advance its run pointer,
add its old run length to the sum of completed run lengths, and
replace its arc and value as follows. The same procedure applies
if the two runs have the same successor.

\emph{Replacing an arc.}
Suppose the new arc out of $v$ is $v\to u$. First remove the
old arc. Find the root $h$ of $v$'s tree and read its omitted-arc
record, if any.

\begin{enumerate}
\item If $v=h$, erase the omitted-arc record at $v$. This removes
its outgoing arc and leaves the tree arcs in place.
\item Otherwise cut the tree arc from $v$ to its parent. The
cut detaches a tree rooted at $v$. If the old tree had an
omitted arc $h\to x$, find the new root of $x$. If it is $v$,
the omitted arc now joins the two trees. Link $h$ below $x$ and
erase the record at $h$, so the combined tree is rooted at $v$.
If $x$ stayed with $h$, keep the omitted arc at $h$.
\end{enumerate}
In either case $v$ now has no outgoing arc and is the root of a
tree with no omitted arc. Its root path consists of $v$, so one
addition sets its value to the length of its new run. If $u$ has
a different root, link $v$ below $u$, leaving the other tree's
omitted-arc record as it was. If $u$ has root $v$, record
$v\to u$ as the omitted arc at $v$. The new arc and the root
path of $u$ then form the unique cycle. Set the successor array
entry for $v$ to $u$. This restores the forest representation
after each individual replacement, even if other switches are
still waiting for their replacements. Once every recorded switch
has been processed, every switch again has a positive remaining
length, and the next batch starts at $x$.

To initialize, create $n+3$ isolated vertices with their initial
values. Insert the first arc of each switch by the same insertion
rule. At the time of insertion the switch has no outgoing arc, so
by the forest representation it is a root with no omitted arc.

\emph{Recovering the output and counting operations.}
In the batch that reaches a terminal, leave the run pointers and
completed-length sums fixed. At each switch read its remaining
length from the tree. Its departure count is the sum of the lengths
of the runs already passed by its pointer, plus the length of the
run at the pointer minus its remaining length. The formula also
applies when the final departure from the switch uses the last
letter of that run, including the overflow letter.

Each cyclic batch uses a constant number of tree operations plus a
constant number per exhausted run. At least one run is exhausted
in each such batch, and each exhaustion advances a pointer. There
are at most $R-n$ such advances because the overflow runs are never
used in a cyclic batch. Initialization and recovery of the counts
each use $O(n)$ tree operations. The final batch uses a constant
number, so there are $O(R+n)$ tree operations altogether.

\emph{Bit lengths and amortization.}
Between completed updates, vertex values lie in $[0,K+2]$.
The only temporary increase beyond that range can occur between
the two path additions that set a zero value to $K+2$. Even then
each vertex value is at most $2(K+2)$.

In the auxiliary binary trees of~\cite[Section~6]{st85}, the cost
field at a node is its vertex value if it is an auxiliary root, and
its vertex value minus its auxiliary parent's value otherwise.
The minimum field is the node's value minus the minimum in its
auxiliary subtree. Thus both fields have absolute value at most
$2(K+2)$. A node's minimum field is the maximum of zero and,
for each auxiliary child, that child's minimum field minus its
cost field. This rule also recomputes the affected minimum fields
after a root-path addition or cut. The local update formulas use
sums, differences, and comparisons of a constant number of
fields. To recover a cost during a descent,
start at an auxiliary root with its absolute cost and add the cost
differences one edge at a time. Each partial sum is the value of
the node reached. Thus $O(B)$ bits suffice for the numerical fields
and arithmetic. Completed-length sums are at most $K+1$, and
vertex and run indices use $O(\log(R+n+2))$ bits.

The amortized analysis of the cited structure starts with
potential zero on the forest of isolated vertices and has
nonnegative potential throughout. Applied to the $O(R+n)$
operations of this trial, it gives the claimed total bound.
\end{proof}

\subsection{Maintaining weights in a balanced tree}
For each switch, store the same constant-weight intervals as in
Section~\ref{sec:elementary} in an AVL tree ordered by left endpoint.
A node for $[c,c')$ stores its exponent $g$, the total weight of
its subtree, and a pending exponent increment for its descendants.
Its own interval has weight $(c'-c)2^g$. The stored subtree total
includes the increment pending at that node. The children's stored
totals will include it once the increment has been passed down.

To add $d$ to all exponents in a subtree, add $d$ to the root's
exponent and pending increment and shift its total left by $d$ bits.
The new exponent and total account for the update at the root itself.
Before descending through a node or changing its children, apply
its pending increment to both child subtrees and clear it at the
node. When the pending increment at a node is zero, its total can
be recomputed by adding its interval weight and the two child
totals. In particular, pass down the increments at the nodes
involved in a rotation before changing the links, and recompute
the totals from the bottom up afterward.

\paragraph{Updating a marked gap.}
For a gap $(a,b)$, the integer indices to update are those in
$[a+1,b)$. Split any interval containing $a+1$ or $b$ in its
interior. To split at $d$, search for the interval $[c,c')$
containing $d$ and pass down pending increments during the search.
Shorten the interval to $[c,d)$, recompute totals on the search
path, and insert $[d,c')$ with the same exponent by AVL insertion.
Existing boundaries require no split. Each split takes a constant
number of operations per node on a search or rebalancing path.

After the splits, double exactly the intervals whose keys lie in
$[a+1,b)$. To find the first such key on a search path, go right
at a key below $a+1$ and left at a key at least $b$. At a key in
the range, double its own interval, update the suffix with keys
at least $a+1$ in the left subtree, and update the prefix with
keys below $b$ in the right subtree. Each one-sided update follows
a single search path. For example, in the suffix search, if the
key is at least $a+1$, double its interval and its whole right
subtree and continue to the left. If the key is below $a+1$,
continue only to the right. The prefix search uses the corresponding
rule with the strict upper bound $b$. At each partially covered
node, pass down the pending increment before the update and
recompute its total on returning. The update visits at most two
boundary paths and updates any wholly covered subtree by changing
only its root. There are at most $1+4T$ intervals per switch after
$T$ rejections, as in Section~\ref{sec:elementary}, so the splits
and doubling together take $O(\log(T+2))$ elementary operations
per gap. This bound also holds during an update of the next round.

\paragraph{Finding a quantile.}
Read $W_v$ at the root and form the integer ranks $q_j$ as in
Section~\ref{sec:elementary}. Start the search for each rank at
the root with a residual rank $q=q_j$. At a node, pass down its
pending increment and let $A$ be the total of its left subtree
and $H=(c'-c)2^g$ the weight of its own interval. If $q\le A$,
go left with the same rank. If $A<q\le A+H$, return
$c+\lfloor(q-A-1)/2^g\rfloor$ by~\eqref{eq:quantile-offset}.
If $q>A+H$, go right with rank $q-A-H$. At each visited node
the rank lies between one and the total of the current subtree.
This takes $O(\log(T+2))$ elementary operations per rank.
The ranks are nondecreasing, so the selected indices come out
in order and repeats can be discarded as they occur. After adding
the required endpoints, the algorithm builds the run list by
scanning the menu. A binary search in the menu locates the gap
for each inspected index that is not a menu point.

The interval and subtree totals are bounded by $W_v<2^{2B}$
by Lemma~\ref{lem:rounds}(c). The same bound holds during a split
or a partial gap update, since the total weight is at most the
weight after the round's update. Every interval is nonempty, so
its exponent is less than $2B$. A pending increment is nonnegative
and at most the exponent at its node. Thus the shifts used to
maintain totals and find quantiles have $O(B)$-bit operands and
results. Forming and rounding the ranks uses $O(B+\log J)$-bit
arithmetic.

\subsection{Total bit cost}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Both tree structures implement the trial and the weight update of
Section~\ref{sec:direct}, so Lemma~\ref{lem:rounds} gives correctness
and $O(nB+1)$ trials. We first count the cost for a valid cutoff with
$B=O(n)$, a condition met by both cutoffs used in this paper.

In each trial there are $O(nJ)$ menu points and runs in total.
Lemma~\ref{lem:tree} gives $O(nJ\log(n+2))$ elementary operations
for the simulation. With $T$ rejections so far, the weight trees use
$O(nJ\log(T+2))$ operations to find the menu points and update at
most two marked gaps per switch. Building the run lists takes
$O(nJ)$ operations. Inspecting the two candidate indices at each
switch takes $O(n\log(J+2))$ operations, using binary search and
\eqref{eq:sorted-prefix}. Since $J=O(n)$ and $T=O(nB)=O(n^2)$,
the total is $O(n^2\log(n+2))$ elementary operations per trial.

The operands have $O(B+\log(n+2))$ bits, including the ranks,
run indices, and pointers into the $O(n(1+T)+nJ)$ stored records.
This space is polynomial in $n$, so Section~\ref{sec:intro}
gives an indexed bit cost of $O((B+\log(n+2))\log(n+2))$ per
elementary operation. The initial weight trees have one node per
switch. Constructing the cutoff $K=n2^n+1$ uses a shift and an
addition, and writing the terminal and counts uses $O(nB)$ bits.
Reading the reduced lists, initializing the structures, and
writing the output all fit within the trial bound. With $B=O(n)$
for this choice of $K$, multiplying by the number of trials gives
$O(n^5\log^2(n+2))$ indexed bit operations.

For the original decision problem, scanning the input and recovering
$N$ from $L=(2N+2)w_N$ takes $O(L\log^2(L+2))$ indexed bit
operations. In the binary search of Section~\ref{sec:intro}, each
candidate length can be computed by shifts and additions in
$O(\log(L+2))$ elementary operations on $O(\log(L+2))$-bit
integers. The $O(\log(L+2))$ candidates therefore cost at most
$O(\log^4(L+2))$ indexed bit operations, which fits the input
bound. Once the lists have been read, Lemma~\ref{lem:reduction}
uses $O(N\log^2(N+2))$ indexed bit operations. It either answers
directly or gives $n\le N-1$ and identifies the decision answer
with the returned terminal. Since $L\ge 2Nw_N$, we have
$n^5\log^2(n+2)=O(L^5)$. Including the input, reduction, and
decision output gives the stated $O(L^5)$ bound.
\end{proof}

\subsection{Dependence on the distance to a terminal}
\begin{corollary}\label{cor:distance}
In a terminating instance, let $D$ be the maximum, over all
switches, of the length of a shortest directed path to an
ordinary terminal. Then $1\le D\le n$ and every true departure
count is less than $2^{D+1}$. Running the algorithm with $K=2^{D+1}$
takes
\[
 O\!\left(n^3(D+1)(D+\log(n+2))\log^2(n+2)\right)
   =\soft\!\left(n^3(D+\log(n+2))^2\right)
\]
indexed bit operations. The $\soft$ notation suppresses
polylogarithmic factors in $n+2$.
\end{corollary}
\begin{proof}
Fix a switch $v$ and a shortest path
$v=v_0\to v_1\to\cdots\to v_k$ to an ordinary terminal, with
$k\le D$. Such a path has no repeated vertex and all vertices
before its endpoint are switches. Hence $1\le k\le n$, giving
$1\le D\le n$. In the true run each labeled arc from a switch
$u$ is used at least $\lfloor y^*_u/2\rfloor$ times, even if both
labels have the same head. Every arrival at an intermediate
switch is followed by a departure.

Starting at $v_0$, these two facts show inductively that
$v_i$ has at least $\lfloor y^*_v/2^i\rfloor$ departures for
$i<k$. The induction uses
$\lfloor\lfloor a/2^i\rfloor/2\rfloor=\lfloor a/2^{i+1}\rfloor$.
The last arc therefore enters the terminal at least
$\lfloor y^*_v/2^k\rfloor$ times. The walk can enter a terminal
at most once, giving $y^*_v<2^{k+1}\le2^{D+1}$.
This is the arc-traversal argument of Dohrau et
al.~\cite[Lemma~2]{arrival}.

A reverse breadth-first search with both ordinary terminals at
distance zero computes $D$ in $O(n)$ elementary operations on
$O(\log(n+2))$-bit integers. Set $K=2^{D+1}$ by a shift. Then
$B=D+2=O(n)$, so the proof of Theorem~\ref{th:main} bounds the
cost by $O(n(D+1))$ trials of $O(n^2\log(n+2))$ elementary
operations each. Each operation costs
$O((D+\log(n+2))\log(n+2))$ indexed bit operations. Their product
includes the search for $D$, the initialization, and the output,
and gives the displayed bound.
\end{proof}

\end{document}